\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amsthm,amssymb,microtype,booktabs,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A sharp Arakelov inequality and nongeodesic maximizers for hyperelliptic fibrations},
  pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\M}{\mathcal M}
\newcommand{\Mb}{\overline{\mathcal M}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{A sharp Arakelov inequality and nongeodesic\\ maximizers for hyperelliptic fibrations}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let~$f:S\to B$ be a non-isotrivial relatively minimal semistable fibration of complex projective curves of genus~$g\ge2$, with smooth total space and base. Let~$D$ be the reduced divisor of singular values, $d=\deg\Omega^1_B(\log D)$ and~$s_f$ the number of separating nodes. For hyperelliptic general fibre we prove
\[
 4\deg f_*\omega_{S/B}+s_f\le(g+1)d.
\]
In every genus equality occurs both with and without separating nodes. We express the deficit as a normalized sum of nonnegative contributions from braid monodromy on pairs of pants. At equality the ordered branch configuration map induces an injection on fundamental groups. In this monodromy action each isotopy class of simple arcs between distinct marks has cyclic or trivial stabilizer.

The maximum hyperelliptic speed~$L_f=2\deg f_*\omega_{S/B}/d$ is therefore~$(g+1)/2$. For every~$g=4m-1$, $m\ge1$, we construct maximizers for which no open part of a marked lift lies in a Teichm\"uller disk. Extending a genus-three example of Beauville, we compute the Hodge bundle and show that the normalized Harder--Narasimhan polygons in this construction correspond bijectively to partitions of~$2m-2$ with parts at most~$m-1$. For all fibrations under the initial hypotheses we obtain~$L_f<g-1/3$.
\end{abstract}

\section{Introduction}\label{sec:intro}

How large can the Hodge degree be relative to the logarithmic canonical degree of the base? The strict Arakelov inequality alone gives no uniform gap as the base varies. We find the exact maximum for hyperelliptic fibrations and show that a maximizer need not trace out a Teichm\"uller curve, even locally.

\subsection{The bounds}
Let~$f:S\to B$ be a non-isotrivial relatively minimal semistable fibration from a smooth complex projective surface to a smooth projective curve, with connected fibres of genus~$g\ge2$. Thus the fibres are reduced with at most nodes, no fibre contains a $(-1)$-curve, and the smooth fibres vary in moduli. Let~$D$ be the reduced divisor of singular values, $U=B\setminus D$ and~$E=f_*\omega_{S/B}$ the Hodge bundle, where~$\omega_{S/B}=\omega_S\otimes f^*\omega_B^{-1}$. Set
\begin{equation*}
 d=\deg\Omega^1_B(\log D)=2g(B)-2+|D|,\qquad
 \lambda_f=\deg E,\qquad L_f=\frac{2\lambda_f}{d}\,.
\end{equation*}
We have~$d>0$, since on the plane or the sphere the lifted period map into a bounded realization of Siegel space would be constant, contradicting non-isotriviality by Torelli.

Following Bieri~\cite[Section 1]{Bie}, we call~$L_f$ the \emph{speed}. Arakelov~\cite[pp.~1287--1289]{Ara} bounded the Hodge degree in his proof of finiteness. Tan~\cite[Theorem 2]{Tan} proved the strict Arakelov inequality~$L_f<g$. We consider the fixed-genus form of Bieri's question~\cite[p.~1874]{Bie}. Can speeds tend to~$g$? Bieri gave bounds when~$|D|/d$ is bounded away from zero and for nonhyperelliptic general fibre~\cite[Theorems 1.2 and 1.3]{Bie}.

A node is \emph{separating} if normalizing the fibre at that node alone disconnects it. Let~$s_f$ count these nodes on~$S$, including every node in a separating chain. Thus a singular value can contribute several nodes or none.

\begin{mainthm}[Hyperelliptic bound]\label{thm:sharp}
If the general fibre is hyperelliptic, then
\begin{equation}\label{eq:main}
 4\lambda_f+s_f\le(g+1)d\,.
\end{equation}
For every~$g\ge2$ equality occurs both with~$s_f=0$ and with~$s_f>0$. Thus the maximum speed is~$(g+1)/2$, and with this leading bound fixed the coefficient of~$s_f$ cannot be increased.
\end{mainthm}

The bound is proved in Sections~\ref{sec:braid} and~\ref{sec:hodge}. The maximum is attained in Section~\ref{sec:examples} by classical Teichm\"uller curves with speeds computed in~\cite[Corollary 4.3]{CM}. Establishing sharpness of the node term requires other examples. In genus two, for instance, Example~\ref{ex:two} has~$d=6$, $\lambda_f=4$ and~$s_f=2$. It attains~\eqref{eq:main} with speed~$4/3$, below the maximum~$3/2$.

\begin{mainthm}[Uniform estimate]\label{thm:all}
Without any assumption of hyperellipticity, $L_f<g-1/3$. More precisely, if the general fibre is nonhyperelliptic and
\begin{equation*}
 \ell=\operatorname{length}\operatorname{coker}
 \big(\operatorname{Sym}^2 f_*\omega_{S/B}\longrightarrow f_*\omega_{S/B}^{\,2}\big)\,,
\end{equation*}
then~$\ell$ is finite and
\begin{equation*}
 g-L_f\ge\frac{g-2}{g}+\frac{2(\ell+1)}{gd}\,.
\end{equation*}
\end{mainthm}

Section~\ref{sec:other} combines the subbundle Arakelov inequality with the strict canonical class inequality. The term~$\ell$ detects rank loss in canonical multiplication, including at smooth hyperelliptic fibres. The estimate complements Bieri's genus-dependent bounds. For example, in genus five with nonhyperelliptic general fibre, Bieri~\cite[Theorem 1.3(iii)]{Bie} already gives~$L_f<4$. Together Theorems~\ref{thm:sharp} and~\ref{thm:all} exclude asymptotic approach to the Arakelov bound at fixed genus, with no restriction on the genus of the base or the number of singular fibres.

\subsection{Equality and monodromy}
For a hyperelliptic family put
\begin{equation*}
 R_f=(g+1)d-4\lambda_f-s_f\,.
\end{equation*}
This integer measures the part of the deficit that remains after separating nodes have been counted. It has a topological description. Order the~$N=2g+2$ branch points of the hyperelliptic quotient on a connected finite \'etale cover~$U'\to U$ of degree~$a$. Let~$B'$ be its smooth compactification. The ordered configuration determines a map
\begin{equation*}
 p:B'\longrightarrow\Mb_{0,N},\qquad p(U')\subset\M_{0,N}\,,
\end{equation*}
where the target compactifies ordered points on a rational curve by stable pointed curves. We write~$p_*$ for the map on fundamental groups induced by the restriction to~$U'$.

Decompose~$U'$ into pairs of pants, that is, spheres with three boundary circles after truncating the punctures. Fix mark~$i$ at infinity and two others at~$0,1$. Tracking all~$N-1$ finite points gives a braid representation~$\rho_i$ of~$\pi_1(U')$. Let~$c$ be the fractional Dehn twist coefficient, normalized to take value one on a positive full twist. For a piece~$P$ define
\begin{equation*}
 h_i(P)=1+\sum_{\gamma\subset\partial P} c(\rho_i(\gamma))\,,
\end{equation*}
with all three circles oriented opposite to the boundary orientation. Section~\ref{sec:braid} proves that~$h_i(P)$ is independent of the basing paths and the two finite normalizing labels. The terms may depend on the decomposition.

\begin{mainthm}[Defect and rigidity]\label{thm:decomp}
For every hyperelliptic fibration in Theorem~\ref{thm:sharp}, every ordering cover and every pants decomposition~$\mathcal D$ as above,
\begin{equation*}
 2a R_f=\sum_{P\in\mathcal D}\sum_{i=1}^{N}h_i(P)\,,\qquad 0\le h_i(P)\le2\,.
\end{equation*}
Each piece with abelian image under~$p_*$ contributes~$N$ to this sum. If~$p_*:\pi_1(U')\to\pi_1(\M_{0,N})$ has nontrivial kernel, then~$R_f\ge\lceil N/(2a)\rceil$. In particular equality in~\eqref{eq:main} forces~$p_*$ to be injective.
\end{mainthm}

Thus equality in~\eqref{eq:main} is equivalent to the vanishing of all the terms for one choice of cover and decomposition. Maximal speed also requires~$s_f=0$. The vanishing imposes stronger restrictions on monodromy. The pure mapping classes obtained by moving the branch points act on isotopy classes of simple arcs between distinct marks, relative to all marks.

\begin{mainthm}[Arc stabilizers]\label{thm:arcs}
In the setting of Theorem~\ref{thm:decomp}, if equality holds in~\eqref{eq:main}, the stabilizer in~$\pi_1(U')$ of every such arc is at most cyclic. If for each~$i$ in a set~$I$ there is an arc from~$i$ with noncyclic stabilizer, then~$2aR_f\ge |I|$.
\end{mainthm}

Section~\ref{sec:rotation} proves this in Corollary~\ref{cor:arc} with a stronger rank estimate. Proposition~\ref{prop:rot} describes equality by the twist coefficients of all words, up to integral characters.

\subsection{Maximizers outside Teichm\"uller disks}
For a vector bundle~$A$ of positive rank put~$\mu(A)=\deg A/\operatorname{rk}A$. Write~$\mu_{\max}(E)$ for the largest slope of a nonzero subbundle of~$E$. The \emph{normalized Hodge polygon} of~$E$ starts at~$(0,0)$. Its segments have horizontal lengths equal to the ranks of the Harder--Narasimhan quotients~$A$ and slopes~$\mu(A)/d$, in decreasing order. Let~$\mathsf{p}(n)$ be the number of partitions of~$n$, including~$\mathsf{p}(0)=1$. Here a Teichm\"uller disk may be generated by any nonzero holomorphic quadratic differential, including a nonsquare.

\begin{mainthm}[Nongeodesic maximizers]\label{thm:new}
For each~$m\ge1$ there exist semistable hyperelliptic fibrations as above of genus~$g=4m-1$, over a common base with the same singular values, such that
\begin{equation*}
 L_f=\frac{g+1}{2}=2m\,,\qquad \mu_{\max}(E)=\frac{d}{3}\,,
\end{equation*}
and no open part of their marked lifts to Teichm\"uller space lies in a Teichm\"uller disk. The exact number of distinct normalized Hodge polygons in the construction of Section~\ref{sec:maximal} is
\begin{equation*}
 P_m=\mathsf{p}(2m-2)-\sum_{j=0}^{m-2}\mathsf{p}(j)\,.
\end{equation*}
The polygons correspond bijectively to partitions of~$2m-2$ with parts at most~$m-1$. All occur over the common base. For~$m=1$ the empty partition contributes one polygon.
\end{mainthm}

The result separates maximal total degree from equality for a subbundle in the bound~$\mu_{\max}\le d/2$. It also answers negatively the question whether every maximizer comes from a Teichm\"uller curve. Section~\ref{sub:near} distinguishes ramification of the parameter from the defect of the normalized image. Example~\ref{ex:near} shows that injectivity can fail arbitrarily close to maximum speed, even for reparametrizations of a single image. We do not classify all maximizers.

The starting family in genus three is due to Beauville~\cite[Section 5, Exemple 2]{Beau}, and its speed was recorded by Bieri~\cite[Example 5.12]{Bie}. Section~\ref{sec:maximal} constructs the higher covers and computes~$E$ by imposing independent jet conditions at simultaneous collisions. For comparison, Kunzweiler~\cite[Theorem 1.1]{Kun} computes integral bases locally for semistable hyperelliptic curves. Yu and Zuo~\cite[Theorem 1.1]{YZ} compute the Weierstrass exponents for hyperelliptic Teichm\"uller curves generated by Abelian differentials. In our construction the splitting involves divisors on the base, but the normalized slopes depend only on the ramification indices of the rational map. Section~\ref{sec:disk} excludes disks by testing two quadratic differentials on a five-pointed sphere. Section~\ref{sec:count} realizes all the partitions using just four prescribed branch values and proves the count.

\subsection{Method and comparison}
The proof singles out one branch point and computes its cotangent degree from twisting of the remaining points around punctures. The bounded defect of the twist coefficient gives a contribution of at most one to that degree per pair of pants. Liu~\cite[Theorem 1.1]{Liu} relates twists along reduction curves of pseudo-periodic monodromy of negative twist to boundary invariants. Here we use the outer twist of an affine braid. Summing the resulting cotangent estimates and applying the covering formulas of~\cite[Section 4]{CH} and~\cite[Proposition 3.1]{Fed} gives the identity in Theorem~\ref{thm:decomp}. Corollary~\ref{cor:cyclic} treats higher cyclic covers with equal branch weights.

Bieri~\cite[Theorem 1.4]{Bie} asserts the existence of semistable hyperelliptic fibrations of speed greater than~$(g+1)/2$. Theorem~\ref{thm:sharp} excludes this possibility. Section~\ref{sec:local} tests the proposed constructions independently of our inequality. The obstruction is a nonunipotent eigenvalue of local monodromy over the stated base.

\section{Cotangent degrees and braid monodromy}\label{sec:braid}

The estimate we need concerns a moving configuration on a rational curve. Fix one of its points at infinity. A rotation of all the other points changes the cotangent frame there. A motion confined to a proper cluster of points contributes no outer twist. We first make this distinction precise near a puncture and then sum over the base.

Let~$B'$ be a smooth connected projective complex curve and~$D'$ a nonempty finite subset. Set~$U'=B'\setminus D'$ and~$d'=2g(B')-2+|D'|>0$. Consider any morphism
\begin{equation*}
 p:B'\longrightarrow\Mb_{0,N},\qquad p(U')\subset\M_{0,N},\qquad N\ge4\,.
\end{equation*}
Here~$\Mb_{0,N}$ parametrizes stable rational curves with~$N$ ordered smooth markings. The class~$\psi_i$ is the first Chern class of the cotangent line along mark~$i$. We will show that~$\deg p^*\psi_i\le d'$ and determine what equality implies for~$p_*$ on fundamental groups.

\subsection{The order of a cotangent frame}
Fix~$i$ and two other labels~$j,k$. Put them at~$\infty,0,1$, respectively, in a coordinate~$z$. In this section only, write~$m=N-1$ for the number of strands. The~$m$ finite points, including~$z_j=0$ and~$z_k=1$, give meromorphic functions~$z_l$ on~$B'$. For~$q\in D'$ put
\begin{equation*}
 A_{i,q}=\min_{l\ne i,j}\operatorname{ord}_q z_l\le0\,.
\end{equation*}
The minimum is nonpositive because~$z_k=1$. We claim that
\begin{equation}\label{eq:poles}
 \deg p^*\psi_i=-\sum_{q\in D'} A_{i,q}\,.
\end{equation}

Over~$U'$ the relative differential~$\tau=d_{\rm fib}(1/z)$ gives a frame at~$i$. Near~$q$ choose~$l$ realizing the minimum and use the coordinate~$z'=z/z_l$. All finite points now have finite limits, including the distinct limits~$0,1$ of~$j,l$. Resolving collisions of sections by blowups leaves the neighbourhood of infinity unchanged. The component containing infinity survives stabilization, since the two finite limits give distinct markings or points of attachment. Thus~$d_{\rm fib}(1/z')=z_l\tau$ is a nonvanishing frame on the stable family near~$q$. The order of~$\tau$ is~$-A_{i,q}$, proving~\eqref{eq:poles}.

\subsection{The outer twist at a puncture}
Loops of the finite points define a homomorphism~$\rho_i:\pi_1(U')\to B_m$ into the braid group on~$m$ strands. Its image is pure. We choose a base configuration and identify its braid group with the standard one by a path. A different path only conjugates the representation. Write~$Z$ for the positive full twist, represented by rotating the configuration counterclockwise through~$2\pi$. We use the fractional Dehn twist coefficient~$c:B_m\to\R$ in the normalization of Feller~\cite[Theorem 1]{Fel}. For~$m\ge3$, $x,y\in B_m$ and~$n\in\mathbb Z$ it satisfies
\begin{equation}\label{eq:properties}
 c(x^n)=n c(x),\qquad |c(xy)-c(x)-c(y)|\le1,\qquad
 c(Z)=1,\qquad c|_{B_{m-1}}=0\,.
\end{equation}
In the last property one strand is set aside. The first two properties give conjugacy invariance by applying the estimate twice to~$yx^ny^{-1}$ and dividing by~$n\to\infty$. They also give additivity on commuting elements by applying the estimate to~$(xy)^n=x^ny^n$.

\begin{lemma}\label{lem:local}
If~$\gamma_q$ is a positive peripheral loop about~$q$, then~$c(\rho_i(\gamma_q))=A_{i,q}$.
\end{lemma}
\begin{proof}
The original path of points is the product of the scalar loop~$z_l$ with the rescaled configuration from the proof of~\eqref{eq:poles}. The action of~$\C^*$ on configurations induces a homomorphism from a product of fundamental groups. After identifying the two base configurations by the constant initial scaling, the scalar loop winds~$A_{i,q}$ times and contributes the central braid~$Z^{A_{i,q}}$.

The rescaled points move in disjoint small disks about their finite limits. At least two disks are occupied. The motion in each disk gives a braid conjugate into~$B_{m-1}$, and motions in distinct disks commute. The rescaled braid therefore has coefficient zero by~\eqref{eq:properties}. Conjugating by a path to the peripheral circle does not change the result.
\end{proof}

\begin{example}[Four points]\label{ex:four}
For~$(\infty,0,1,t)$ over~$\PP^1\setminus\{0,1,\infty\}$ take~$i$ at infinity. The three minima at~$t=0,1,\infty$ are~$0,0,-1$. Thus the cotangent degree is one. Near~$t=\infty$ the factor~$t$ contributes one negative turn while the rescaled points~$0,1/t,1$ have only a two-strand collision.
\end{example}

\subsection{Summing over pairs of pants}
Truncate the punctures by small circles. In a pants decomposition~$\mathcal D$ there are~$d'$ pieces, since each has Euler characteristic~$-1$. On each piece~$P$ take the three boundary loops opposite to their induced orientations. This gives the counterclockwise convention at punctures. Reversing the order as well as the orientations in the boundary relation, we can base and order the loops so that~$\alpha\beta\gamma=1$. Put
\begin{equation}\label{eq:defect}
 h_i(P)=1+c(\rho_i(\alpha))+c(\rho_i(\beta))+c(\rho_i(\gamma))\,.
\end{equation}
Since~$c(\rho_i(\gamma))=-c(\rho_i(\alpha\beta))$, the bound in~\eqref{eq:properties} gives~$0\le h_i(P)\le2$.

Basing paths change the three braids by conjugation. Changing the two finite normalizing labels acts on all points by a variable affine transformation. Its translation part is contractible and its nonzero scalar adds a winding character to~$c\circ\rho_i$. The values of this character on the three boundary loops sum to zero. Thus~$h_i(P)$ is independent of both choices.

\begin{prop}\label{prop:psi}
For every marked map as above, every mark~$i$ and every pants decomposition,
\begin{equation}\label{eq:psi}
 d'-\deg p^*\psi_i=\sum_{P\in\mathcal D}h_i(P)\ge0\,.
\end{equation}
If~$p_*\pi_1(P)$ is abelian in~$\pi_1(\M_{0,N})$, then~$h_i(P)=1$ for every~$i$.
\end{prop}
\begin{proof}
Each internal circle occurs twice with opposite orientations, so the coefficients cancel. By Lemma~\ref{lem:local} the remaining sum is~$\sum_q A_{i,q}$. Adding one per piece and using~\eqref{eq:poles} proves the identity. The normalization defines a map from~$\M_{0,N}$ to the configuration space, so~$\rho_i$ factors through~$p_*$. On an abelian image the three coefficients sum to zero by additivity.
\end{proof}

\subsection{Faithfulness at equality}
If~$p_*$ kills a boundary loop of a pair of pants, the image of that pants group is cyclic. Consequently that piece contributes one at each mark. To detect an arbitrary relation we pass to a finite cover on which it is represented by a simple loop.

\begin{prop}\label{prop:word}
If~$p_*:\pi_1(U')\to\pi_1(\M_{0,N})$ has nontrivial kernel, then~$d'-\deg p^*\psi_i\ge1$ for every~$i$. Thus equality~$\deg p^*\psi_i=d'$ for a single mark forces~$p_*$ to be injective.
\end{prop}
\begin{proof}
A compact core of~$U'$ retracts onto an embedded bouquet of~$2g(B')+|D'|-1$ circles. Orient these circles to obtain a free basis. Represent a nonidentity kernel element up to conjugacy by a cyclically reduced word of length~$l$.

We use the graph completion argument of Stallings~\cite[Section 6.1]{Sta}. Make a cycle with~$l$ distinct vertices and directed labelled edges reading the word, traversing an edge backwards for an inverse letter. The arrows for each generator form a partial bijection of the vertices. Two outgoing or two incoming arrows of that label at one vertex would give a cancellation, possibly at the cyclic join. Complete each partial bijection to a permutation. The resulting covering of the bouquet is connected because the original cycle visits all vertices. It has degree~$l$ and contains the cycle as an embedded circle.

Pull this cover back by the retraction and extend it over the punctured ends. The circle is simple upstairs and noncontractible since its projection is nontrivial. The lifted configuration map kills its class by construction. Equip the covering with the lifted complex structure and compactify using power maps at punctures. The logarithmic degree and the cotangent degree both multiply by~$l$. If the lifted circle is peripheral use its end, and otherwise include it as a cut. At least one pair of pants now has cyclic image. By Proposition~\ref{prop:psi} on the cover,
\begin{equation*}
 l\big(d'-\deg p^*\psi_i\big)\ge1\,.
\end{equation*}
The difference in parentheses is integral by~\eqref{eq:poles}, proving the assertion.
\end{proof}

\section{The Hodge degree and separating nodes}\label{sec:hodge}

Two divisor classes on the pointed rational moduli space explain the two terms in the hyperelliptic inequality. The cotangent classes measure the motion of the branch points. The boundary divisors for odd splits record the separating nodes of the double cover.

\subsection{The marked quotient}
Return to the fibration in Theorem~\ref{thm:sharp}. All its smooth fibres are hyperelliptic. Indeed the existence of a degree-two line bundle with at least two sections is a closed condition by semicontinuity and properness of the relative degree-two Picard scheme.

The relative canonical map over~$U$ realizes the hyperelliptic quotient on each fibre. Its images form a smooth family of rational normal curves of degree~$g-1$. To see flatness, take the graded image of multiplication from the symmetric algebra of the Hodge bundle to the canonical algebra. In degree~$j\ge1$ the rank is constantly~$j(g-1)+1$, since products of binary forms span all forms of the product degree. The graded image is therefore locally free in each degree and commutes with restriction to fibres. Its relative projective spectrum gives the asserted family.

The map onto this smooth surface is proper and quasi-finite, hence finite. It is flat since its source is smooth and its target is regular of the same dimension. Locally the trace splitting writes the double cover as~$w^2=h$. On every fibre the zeros of~$h$ are simple by smoothness, and there are~$N=2g+2$ of them by Riemann--Hurwitz. Thus the branch divisor is finite \'etale over~$U$. Ordering the points on a connected finite \'etale cover~$U'\to U$ of degree~$a$ gives a morphism to~$\M_{0,N}$, which extends by properness to~$p:B'\to\Mb_{0,N}$ on the smooth compactification. There must be punctures. Otherwise the map to the affine variety of normalized configurations is constant, forcing isotriviality because a reduced branch divisor determines the double cover of a rational curve up to isomorphism. For~$D'=B'\setminus U'$, Riemann--Hurwitz gives
\begin{equation*}
 d'=\deg\Omega^1_{B'}(\log D')=ad\,.
\end{equation*}

\subsection{Boundary multiplicities}
Write~$\lambda$ for the Hodge class and~$\delta_{\rm red}$ for the total separating boundary class on stable curve moduli. We use the rational classes on the coarse space whose pullbacks to the moduli stack are the Hodge class and the sum of the reduced separating divisors, respectively. In particular, the coefficient of a separating node is measured in a smoothing coordinate on the stable family. Passing to a parameter on the coarse quotient can change that coefficient at a curve with automorphisms.

Let~$\mu:B\to\Mb_g$ be the stable moduli map. In these conventions,
\begin{equation}\label{eq:base}
 \deg\mu^*\lambda=\lambda_f,\qquad
 \deg\mu^*\delta_{\rm red}=s_f\,.
\end{equation}
For the first equality, resolving a stable node with equation~$xy=t^b$ preserves the dualizing sheaf under pullback. The relative generator~$dx/x=-dy/y$ is a logarithmic generator in the successive charts. On each contracted rational component the dualizing differential is determined by the opposite residues at its two ends. Thus the spaces of differentials agree on every fibre, and base change gives the same Hodge bundle. See~\cite[Section 2.3]{CM} for the class convention.

For the second equality, the smoothing parameter~$t^b$ contributes~$b$ when the node separates. Resolving it inserts a chain of~$b-1$ rational curves, giving~$b$ nodes. Subdivision of an edge of the dual graph preserves the separating character of each new edge. Thus the count on the smooth total space equals the sum of the separating thicknesses on the stable model. This agrees with~\cite[pp.~464, 470--471, (4.10)]{CH} and~\cite[Section 1, (1.4)--(1.5)]{Nodes}. The local resolution is described in~\cite[Section 55.14]{Stacks}.

\subsection{Pullback from stable curve moduli}
For~$2\le k\le\lfloor N/2\rfloor$ let~$\Delta_k$ be the sum of reduced boundary divisors splitting off~$k$ labels. Count each unordered split once, also when~$2k=N$. Let~$\Phi_{N,r}$ denote the morphism of coarse moduli spaces assigning the cyclic cover of degree~$r$ with all branch weights one, where~$r\ge2$ divides~$N$ and the target genus~$(N-2)(r-1)/2$ is at least two.

Fedorchuk's formulas~\cite[Definition 2.1 and Proposition 3.1, (3.2)]{Fed} give
\begin{align}
 \Phi_{N,r}^*\lambda
 &=\frac{r}{12}\left[(1-r^{-2})\sum_{i=1}^N\psi_i
 -\sum_k\left(1-\frac{\gcd(k,r)^2}{r^2}\right)\Delta_k\right]\,,\label{eq:fed}\\
 \Phi_{N,2}^*\delta_{\rm red}
 &=\frac12\sum_{k\ {\rm odd}}\Delta_k\,.\label{eq:sep}
\end{align}

The factor~$1/2$ can be seen at a generic odd split. The double cover is branched at the node on both components, so the two preimages of the components meet at a single separating node. In local branch coordinates the map is~$(x,y)\mapsto(x^2,y^2)$. A smoothing~$xy=u$ upstairs gives parameter~$u^2$ on the pointed rational curve. At an even split there are two nodes over the attaching point before stabilization and neither separates. When~$k=2$, a rational component contracts and leaves one nonseparating node.

On the coarse spaces, the composite of~$B'\to B$ with~$\mu$ agrees with~$\Phi_{N,2}\circ p$ over~$U'$ and hence everywhere by separatedness. Put~$b_{\rm odd}=\sum_{k\ {\rm odd}}\deg p^*\Delta_k$. Applying~\eqref{eq:base}--\eqref{eq:sep} gives
\begin{equation}\label{eq:hodge}
 8a\lambda_f=\sum_{i=1}^N\deg p^*\psi_i-b_{\rm odd},\qquad b_{\rm odd}=2a\,s_f\,.
\end{equation}
In particular, the odd boundary degree has an interpretation on the original base even when the branch points are permuted by monodromy.

\subsection{The defect on the original base}
\begin{proof}[Proof of Theorem~\ref{thm:decomp} and the bound in Theorem~\ref{thm:sharp}]
Subtract~\eqref{eq:hodge} from~$Nd'=2a(g+1)d$ and apply Proposition~\ref{prop:psi}. With~$R_f=(g+1)d-4\lambda_f-s_f$ we obtain
\begin{equation}\label{eq:decomp}
 2a R_f=\sum_{i=1}^{N}\big(d'-\deg p^*\psi_i\big)
       =\sum_{P\in\mathcal D}\sum_{i=1}^{N}h_i(P)\,.
\end{equation}
This proves nonnegativity and shows why the right side divided by~$2a$ is integral and independent of the ordering cover. Every piece with abelian image contributes~$N$. If the kernel of~$p_*$ is nontrivial, Proposition~\ref{prop:word} gives at least one for each of the~$N$ cotangent deficits. Hence~$R_f\ge\lceil N/(2a)\rceil$.

Vanishing of~$R_f$ forces every local term to vanish for every decomposition on every ordering cover. Conversely, vanishing of all terms for one choice gives~$R_f=0$. Finally,
\begin{equation}\label{eq:speeds}
 \frac{g+1}{2}-L_f=\frac{s_f+R_f}{2d}\,,
\end{equation}
so attaining the maximum also requires~$s_f=0$.
\end{proof}

\begin{cor}[Cyclic covers]\label{cor:cyclic}
For any pointed map as in Section~\ref{sec:braid} and~$r$ as in~\eqref{eq:fed},
\begin{equation*}
 \frac{2\deg(\Phi_{N,r}\circ p)^*\lambda}{d'}
 \le \frac{N(r^2-1)}{6r}
 -\frac{1}{6rd'}\sum_k\big(r^2-\gcd(k,r)^2\big)\deg p^*\Delta_k\,.
\end{equation*}
Equality holds precisely when~$h_i(P)=0$ for every mark and every piece of one pants decomposition.
\end{cor}
\begin{proof}
By~\eqref{eq:psi} and~\eqref{eq:fed}, the right side minus the left side equals
\begin{equation*}
 \frac{r^2-1}{6rd'}\sum_{i,P}h_i(P)\,.\qedhere
\end{equation*}
\end{proof}

\section{Sharpness and the two sources of loss}\label{sec:examples}

Formula~\eqref{eq:speeds} separates the loss due to separating nodes from the loss measured by braid monodromy. We first recall families for which both vanish, then give examples in which exactly one vanishes.

\subsection{Maximal speed in every genus}
\begin{proof}[Proof of sharpness for~$s_f=0$ in Theorem~\ref{thm:sharp}]
The equality examples come from hyperelliptic Teichm\"uller curves. To see that they exist for every~$g$, take a strictly convex centrally symmetric polygon with~$4g+2$ vertices in~$\mathbb Z^2$, centred at the origin. One can perturb a regular polygon in opposite pairs to rational coordinates and clear denominators.

Identify opposite sides by translations. The vertex identifications are generated by steps~$2g$ and~$2g+2$ modulo~$4g+2$. There are two vertex classes exchanged by the half-turn. The resulting surface has genus~$g$, with two vertices, $2g+1$ edges and one face. The total angle is~$4g\pi$, so each class has cone angle~$2g\pi$ and gives a zero of order~$g-1$ of the translation differential.

The half-turn fixes the centre and the~$2g+1$ pairs of edge midpoints. Riemann--Hurwitz gives a rational quotient. The differential changes sign, so its square descends to a quadratic differential with one zero of order~$2g-2$ and~$2g+2$ simple poles. The integral vertices and gluing translations give a cover of the square torus branched only over the origin. The half-turn remains holomorphic under real linear deformations because its derivative is~$-I$.

This torus cover generates a Teichm\"uller curve even if its period lattice is a proper sublattice of~$\mathbb Z^2$. Indeed, the covers of the punctured torus of a fixed degree are described by pairs of permutations up to simultaneous conjugation. A finite-index subgroup of~$\mathrm{SL}_2(\mathbb Z)$ therefore lifts to affine maps. The lattice criterion applies by~\cite[Section 3, Corollary 3.3 and the torus example]{Mc}. The resulting orbit also satisfies the regularity hypothesis of~\cite[Definition 1]{EKZ}. If there are~$n$ squares, the cylinder holonomies after area normalization belong to~$A\mathbb Z^2/\sqrt n$ for some~$A\in\mathrm{SL}_2(\R)$. Two nonparallel vectors have absolute determinant at least~$1/n$, so they cannot both have length less than~$1/\sqrt n$.

Take a finite unramified orbifold cover carrying a relatively minimal semistable family with regular total space, as in~\cite[Sections 3.1--3.3]{CM}. Its cusps are exactly the singular values. The Hodge degree formula identifies~$L_f$ with the sum of the nonnegative Lyapunov exponents of the full first cohomology~\cite[Theorem 4.1]{CM}. The hyperelliptic formula of Eskin, Kontsevich and Zorich~\cite[Corollary 1, p.~222]{EKZ} now gives
\begin{equation*}
 L_f=\frac14\sum_{j:\,d_j\ {\rm odd}}\frac1{d_j+2}
     =\frac{2g+2}{4}\,,
\end{equation*}
where~$d_j$ runs over the orders downstairs and simple poles count as~$-1$. This is the value in~\cite[Corollary 4.3, (12)]{CM}. By~\eqref{eq:speeds} both~$s_f$ and~$R_f$ vanish.
\end{proof}

\subsection{A sharp node coefficient in even genus}
\begin{example}\label{ex:two}
Let~$g\ge2$ be even and~$m=g+1$. There is a fibration over~$\PP^1_s$ with
\begin{equation*}
 d=2m,\qquad \lambda_f=\frac{m^2-1}{2},\qquad s_f=2,\qquad R_f=0\,.
\end{equation*}
For~$g=2$ this gives~$4\lambda_f+s_f=3d$ but~$L_f=4/3<3/2$.
\end{example}
\begin{proof}
Consider the smooth projective models of
\begin{equation}\label{eq:genustwo}
 y^2=(x^m-1)(x^m-s^{2m})
\end{equation}
over the complement of~$0,\infty$ and the~$2m$ roots of~$s^{2m}=1$. The branch sections are~$x=\zeta$ and~$x=s^2\zeta$ for~$\zeta^m=1$. Their ordered configuration varies, so the family is non-isotrivial.

At each root of~$s^{2m}=1$ the~$m$ disjoint pairs of branch sections meet transversely. The double cover has two rational components joined at~$m$ nodes. Each node has local equation~$uv=t^2$ up to a unit for a base parameter~$t$, by completing the square in the two colliding linear factors. Resolution inserts a rational component at each node and none of the resulting nodes separates. The inserted components have self-intersection~$-2$ and the two original components have self-intersection~$-m$.

At~$s=0$ introduce the component with coordinate~$X=x/s^2$ by taking the closure of the graph of this change of coordinates. Near the attaching point the target equation is~$xV=s^2$ with~$V=1/X$. Normalize in the double cover. On the new component use~$Y=y/s^m$, so
\begin{equation*}
 Y^2=(s^{2m}X^m-1)(X^m-1)\,.
\end{equation*}
Near the attaching point~$y^2=x^m(x^m-1)(1-V^m)$. After taking a square root of the unit~$(x^m-1)(1-V^m)$, the normalization is
\begin{equation*}
 x=u^2,\qquad V=v^2,\qquad uv=s\,.
\end{equation*}
Indeed~$u$ is~$y/x^{(m-1)/2}$ divided by that square root, and~$v=s/u$. These integral elements give a smooth chart with the same function field. Each component is covered with branching at~$m$ marks and the node. The fibre therefore consists of two curves of genus~$(m-1)/2$ meeting in one separating node. Replacing~$(x,s,y)$ by~$(1/x,1/s,y/(x^ms^m))$ preserves~\eqref{eq:genustwo} and gives the same description at infinity. This produces a relatively minimal semistable model with~$s_f=2$ and~$d=2m$.

It remains to compute the cotangent degrees. In~$\PP^1_x\times\PP^1_s$ a constant section has self-intersection zero and each moving section has self-intersection four, the degree of the pullback of~$T_{\PP^1}$ by a map of degree two. At the~$2m$ values with transverse collisions each section loses one per fibre. The~$m$ moving sections require two further blowups at each of~$0,\infty$ to separate, since the contacts have order two. Upon stabilization only unmarked two-pointed components are contracted, away from the sections. The final self-intersection at every mark is thus~$-2m$. The cotangent line is dual to the normal line of a section, so every~$\psi_i$ has degree~$2m$. The sections are already ordered. Equations~\eqref{eq:decomp} and~\eqref{eq:speeds} now give the claimed numbers.
\end{proof}

\subsection{A sharp node coefficient in odd genus}
\begin{example}\label{ex:odd}
For every odd~$g=2k-1\ge3$ there is a semistable hyperelliptic family with~$s_f>0$ and~$R_f=0$.
\end{example}
\begin{proof}
Let~$\zeta$ be a primitive cube root of unity and let~$\mu_3$ be the set of cube roots of unity. Start with the six points~$\mu_3\cup t\mu_3$ on the~$x$-line over~$T=\PP^1_t\setminus(\{0,\infty\}\cup\mu_3)$. Use the rational map from the~$y$-line defined by
\begin{equation*}
 y^k=F(x),\qquad F(x)=\frac{x-1}{x-\zeta}\,.
\end{equation*}
It is totally ramified over~$1,\zeta$. Mark the~$4k$ preimages of the other four points. There are~$k$ constant marks over~$\zeta^2$ and three groups of~$k$ moving marks over~$t\mu_3$. This configuration varies, since at~$t=0$ the moving marks collide in triples at the~$k$ distinct points above~$x=0$ while all constant marks remain distinct and separate from them.

Adjoin~$k$th roots of~$F(\alpha t)$ for~$\alpha\in\mu_3$ to label the moving points. Write~$C$ for the smooth compactification of this connected cover and~$a_0$ for its degree over the~$t$-line. It is unramified outside~$\mu_3$. At each point of~$\mu_3$ one radicand has a simple zero, one a simple pole and the third is a unit. Since local units have analytic~$k$th roots, the ramification index is exactly~$k$. The logarithmic degree on~$C$ with the inverse images of all five punctures removed is~$3a_0$.

We compute the self-intersections on the stable marked rational family. In~$\PP^1_y\times C$ each constant section starts with self-intersection zero. Each moving section starts with~$2a_0/k$, since its~$k$th power has degree~$a_0$. Blowing up a common point lowers the self-intersection of every section through it by one.
\begin{itemize}
\item Above~$0$ and~$\infty$ there are~$k$ transverse triple collisions per fibre. The map from the~$y$-line is unramified over both points, and the three functions~$\alpha t$ have distinct tangent directions there in local coordinates. Each moving section loses~$2a_0$ in all.
\item Above each~$t_0\in\mu_3$ the two groups over~$1,\zeta$ each form a transverse cluster of~$k$ marks, at~$y=0,\infty$ respectively. The third group meets the constant sections in~$k$ separate pairs with contact order~$k$. Indeed the map to the~$x$-line is unramified at these pairs and~$t-t_0$ has order~$k$ on~$C$. Each pair takes~$k$ blowups to separate.
\end{itemize}
Each constant section therefore loses~$3(a_0/k)k=3a_0$. Each moving section is in a transverse cluster at two of the three values of~$t_0$ and meets a constant at the third. Its final self-intersection is
\begin{equation*}
 \frac{2a_0}{k}-2a_0-\frac{2a_0}{k}-a_0=-3a_0\,.
\end{equation*}
The original component has at least three special points in each limiting configuration, and the final components carrying separated clusters are stable. Only unmarked intermediate components contract. Every cotangent degree is therefore~$3a_0$. Each triple at~$0$ or~$\infty$ splits off three labels, giving a positive odd boundary degree.

Take the hyperelliptic double cover branched at the~$4k$ marks. Over the open base it is given by the square root of the monic product of the corresponding linear factors in~$y$. To obtain a semistable family it suffices to make a further finite cover ramified only above the five punctures. Here are details ensuring that this step preserves the degree calculation. By stable reduction~\cite[Theorem 109.24.3]{Stacks}, at each missing point stable reduction is possible after a finite extension of the completed local field. Over~$\C((u))$ such an extension is obtained by adjoining a root of the uniformizer, since the residue field is algebraically closed and units admit roots. Choose~$M$ divisible by~$k$ times all the required local degrees and adjoin the~$M$th roots of~$t-b$ for~$b\in\{0\}\cup\mu_3$ to~$\C(C)$. The local indices over the~$t$-line at all five punctures, including infinity, are~$M$. Over~$C$ they are therefore multiples of the required degrees. This gives stable reduction over every completed local field.

Take a relatively minimal regular projective model over the new base by resolving a projective model and contracting vertical exceptional curves. It remains regular and relatively minimal over each completed local ring. Indeed completion leaves the completed local rings at points of the special fibre unchanged, as well as the components and their self-intersections. Hence its special fibres are reduced and nodal by~\cite[Lemma 55.14.5]{Stacks}.

Every puncture still has singular fibre. A boundary component of the pointed moduli space maps into the stable boundary by the odd and even split descriptions in Section~\ref{sec:hodge} and closedness. Thus the logarithmic degree, the cotangent degrees and the odd boundary degree all multiply by the degree of this last cover. Equations~\eqref{eq:hodge} and~\eqref{eq:decomp} give~$s_f>0$ and~$R_f=0$.
\end{proof}

Together, Examples~\ref{ex:two} and~\ref{ex:odd} show that increasing the coefficient of~$s_f$ above one while keeping the right side~$(g+1)d$ would fail in every genus. This completes the proof of Theorem~\ref{thm:sharp}.

\subsection{Ramification over smooth fibres}
\begin{example}\label{ex:ram}
Start with a maximal family from the first part of this section. Pass to the ordering cover~$B'$ and resolve the base change at the nodes. The Hodge bundle pulls back, as in~\eqref{eq:base}. Now make a connected double cover of~$B'$ branched at~$b>0$ distinct points of~$U'$ and nowhere else. Such covers exist for large even~$b$ by taking a general section of the square of a sufficiently ample line bundle.

For the resulting family~$\widetilde f$, the logarithmic degree is~$2d'+b$ and the Hodge degree doubles in the last step. Each cotangent degree is~$2d'$ and the sum of the pants terms is~$Nb$ by~\eqref{eq:psi}. Thus
\begin{equation*}
 s_{\widetilde f}=0,\qquad R_{\widetilde f}=(g+1)b,\qquad
 L_{\widetilde f}=\frac{(g+1)d'}{2d'+b}\,.
\end{equation*}
All the loss in speed comes from ramification over smooth fibres.
\end{example}

\section{Maximal families from five points}\label{sec:maximal}

Take a primitive cube root of unity~$\zeta$ and set
\begin{equation*}
 T=\PP^1_t\setminus(\{0,\infty\}\cup\mu_3)\,,\qquad
 \mu_3\cup\{t,\zeta t\}\ \subset\ \PP^1_x\,.
\end{equation*}
The three fixed marks and the two moving marks play different roles. At a missing parameter the only collisions are transverse pairs. A constant section has initial self-intersection zero and meets the moving sections twice in total. A moving section starts at self-intersection two and meets the other sections five times. Blowing up the collisions gives cotangent degrees~$2,2,2,3,3$. Only the moving marks reach the logarithmic degree~$3$. We will keep their inverse images as branch points and absorb the fixed marks into a ramified map.

\subsection{The rational maps}\label{sub:maps}
We extend the two-graph construction of Beauville~\cite[Section 5, Exemple 2, pp.~106--107]{Beau}. In the original construction all ramification indices at ramified points are two. We allow higher even indices and resolve the resulting collisions after base change.

Fix a quotient~$V:\PP^1_z\to\PP^1_x$ by the Klein four group, for instance~$z\mapsto z^2+z^{-2}$ followed by a fractional linear transformation carrying its three branch values to~$\mu_3$. The set~$Z_0=V^{-1}(\mu_3)$ has six points of local degree two. Take any rational map
\begin{equation*}
 F:\PP^1_y\longrightarrow\PP^1_z
\end{equation*}
of degree~$m\ge1$ branched only over~$Z_0$. Write~$\pi=V\circ F$, $h=4m$, and~$Y=\pi^{-1}(\mu_3)$. For~$u\in Y$ write~$k_u$ for the local degree of~$F$ at~$u$. Thus the local degree of~$\pi$ is~$2k_u$. Riemann--Hurwitz gives
\begin{equation}\label{eq:indices}
 \sum_{u\in Y}(k_u-1)=2m-2\,,\qquad |Y|=4m+2\,.
\end{equation}

Over~$T$ take the hyperelliptic double cover of~$\PP^1_y$ branched at~$\pi^{-1}\{t,\zeta t\}$. More explicitly, write~$\pi=[A:B_0]$ in coprime binary forms of degree~$h$. In affine parameter~$t$ the equation is
\begin{equation}\label{eq:cover}
 w^2=(A-tB_0)(A-\zeta tB_0)\,.
\end{equation}
It has genus~$h-1$. Order the~$2h$ points by taking the smooth compactification~$\tau:C\to\PP^1_t$ of a connected component of the ordering cover. One may also use any finite cover factoring through this one and unramified over~$T$. Put~$M=\tau^*\OO_{\PP^1}(1)$ and~$n=\deg\tau=\deg M$. Here~$C$ itself will be the base of the fibration. No further ordering cover is needed, so we may take~$a=1$ in Theorem~\ref{thm:decomp}.

\subsection{The semistable model}\label{sub:model}
In~$\PP^1_y\times C$ the sum of the graph sections has line bundle~$\OO_{\PP^1}(2h)\boxtimes M^2$ by homogenizing~\eqref{eq:cover}. At a point~$p\in C$ with ramification index~$b_p$ over a missing value, the following list describes all collisions.
\begin{itemize}
\item Over~$0$ and~$\infty$ there are~$h$ pairs, each of contact order~$b_p$. Indeed the two values coalesce transversely on the parameter line and~$\pi$ is unramified above their limit.
\item Over~$\rho\in\mu_3$ the two limiting values~$\rho,\zeta\rho$ are distinct. At every~$u$ over either value, $2k_u$ sections meet with common contact order~$b_p/(2k_u)$. In parameters~$v$ at~$u$ and~$s$ at~$p$, the equation is~$v^{2k_u}=s^{b_p}$ up to a unit. Ordering the sections implies~$2k_u\mid b_p$, and their leading coefficients are distinct.
\end{itemize}

A cluster of contact order~$l$ separates after~$l$ consecutive blowups, replacing~$v$ by~$v/s$ at each step. The centres are smooth points of the current fibre. At a centre on~$2k$ sections replace the pulled-back square root of the branch line bundle by its twist by~$-k$ times the new exceptional curve. At the end we obtain a line bundle~$\mathcal L$ on a surface~$P$ whose square cuts out the disjoint strict transforms. The double cover branched there is smooth and projective. Its fibres are reduced with only nodes, since the cover is unramified at the nodes and the sections meet the smooth locus of each fibre transversely.

The original rational component has at least four attachments. Indeed over~$\rho$ each of the two limiting values has at least two inverse points under~$\pi$, and over~$0,\infty$ there are~$h$ pairs. This component lifts to two copies, as does each unmarked intermediate component. Each terminal component lifts to a connected curve of genus~$k-1$ with two attachments, one towards each copy of the original component. The dual graph thus consists of at least four paths joining the two original vertices. No edge separates and no rational component has just one attachment. By adjunction there is no vertical exceptional curve of the first kind. The singular values are precisely~$D=\tau^{-1}(\PP^1\setminus T)_{\rm red}$. The family varies, since the ordered branch configuration has a stable limit with distinct components over~$0$. In particular for this fibration~$f:S\to C$,
\begin{equation}\label{eq:dthree}
 d=3n\,,\qquad s_f=0\,.
\end{equation}

\subsection{The Hodge bundle}\label{sub:jets}
Put~$E=f_*\omega_{S/C}$. For~$u\in Y$ define the integral divisor
\begin{equation*}
 H_u=\frac{1}{2k_u}\tau^*\big([\pi(u)]+[\zeta^{-1}\pi(u)]\big)\,,\qquad
 \deg H_u=\frac{n}{k_u}\,.
\end{equation*}
The coefficient of~$p$ in~$H_u$ is the contact order for the cluster at~$u$ (zero when there is no such cluster).

\begin{prop}\label{prop:jets}
For every~$F$ and~$\tau$ as above there is an isomorphism
\begin{equation}\label{eq:split}
 E\simeq M^{\oplus(2m+1)}\oplus
 \bigoplus_{u\in Y}\ \bigoplus_{j=1}^{k_u-1} M(-jH_u)\,.
\end{equation}
In particular~$L_f=2m=(g+1)/2$ and~$\mu_{\max}(E)=d/3$.
\end{prop}
\begin{proof}
Let~$q:P\to C$ be the blown-up rational family. The dualizing sheaf of a double cover is the pullback of~$\omega_{P/C}\otimes\mathcal L$, as follows from adjunction in the total space of~$\mathcal L$. The direct image of the structure sheaf is~$\OO_P\oplus\mathcal L^{-1}$, and~$q_*\omega_{P/C}=0$ by the rational generic fibre. Hence~$E=q_*(\omega_{P/C}\otimes\mathcal L)$.

Before blowing up, this direct image is~$W\otimes M$, where~$W=H^0(\PP^1_y,\OO(h-2))$. At a centre of multiplicity~$2k$ the canonical divisor gains the exceptional curve and the square root loses~$k$ copies of it. Thus the new sections are the old sections subject to vanishing of order~$k-1$ at the centre. There are no conditions at collisions of pairs.

For a cluster at~$u$ over~$p$ let~$k=k_u$ and~$l=b_p/(2k)$. Expand an old section using a coordinate~$v$ and a frame of~$\OO(h-2)$ chosen on the~$y$-line independently of~$p$. In a local frame of~$M$ write it as~$\sum_{i\ge0} c_i(s)v^i$. In the chart of the~$r$th blowup substitute~$v=s^r v_r$ and divide by~$s^{r(k-1)}$. For~$1\le r\le l$ regularity requires
\begin{equation*}
 \operatorname{ord}_s c_i\ge r(k-1-i)\qquad(0\le i<k-1)\,.
\end{equation*}
These conditions suffice, since they test the order at the generic point of each exceptional divisor and the original section is regular elsewhere. For each~$i$ the last condition is strongest. It says exactly that the coefficient vanishes along~$(k-1-i)H_u$.

It remains to see that all these coefficients can be used as simultaneous coordinates. The evaluation of~$W$ on the divisor~$\sum_{u\in Y}(k_u-1)[u]$ is surjective. The kernel sheaf on the line has degree~$h-2-(2m-2)=2m$, so its first cohomology vanishes. Choose a basis of its space of sections and lift the individual jet coordinates at all~$u$ to complete that basis. This gives~\eqref{eq:split} even when different clusters occur over the same parameter. Taking degrees yields
\begin{equation*}
 \frac{\deg E}{n}=2m+1+\sum_{u\in Y}\sum_{j=1}^{k_u-1}\frac{j}{k_u}
 =2m+1+\frac12\sum_{u\in Y}(k_u-1)=3m\,.
\end{equation*}
Here the summand~$M(-jH_u)$ has degree~$n(1-j/k_u)$, and we have reversed the inner summation index. The largest summand degree is~$n$. Now apply~\eqref{eq:dthree}.
\end{proof}

For~$m=1$ this is Beauville's Klein four example, with the speed~$L_f=2$ computed in~\cite[Example 5.12]{Bie}. One may dispense with the ordering cover. On the parameter line blow up only the transverse intersections over~$0,\infty$. Over each~$\rho\in\mu_3$ the branch curve is smooth and tangent to the fibre at four distinct points. There the local equation is~$w^2=v^2-s$ after absorbing a unit. The surface is smooth and the two rational components of the fibre meet in four nodes. The only blowups had branch multiplicity two, so the direct image is unchanged. The genus is three, the five singular values give~$d=3$, and~$E\simeq\OO_{\PP^1}(1)^{\oplus3}$. For this case the splitting also follows from the known degree and the subbundle bound~\cite[Theorem 1.3]{LYZ}. The three line summands on~$\PP^1$ have integral degrees at most~$3/2$ and sum to three.

\section{Excluding Teichm\"uller disks}\label{sec:disk}

A Teichm\"uller disk is the complex geodesic in Teichm\"uller space obtained by affine deformation in the flat coordinates of a nonzero integrable quadratic differential. We allow nonsquares. For marked curves simple poles are allowed at the marks. The bound on~$\mu_{\max}$ in Proposition~\ref{prop:jets} concerns one-forms, so we need a separate argument for quadratic differentials.

\begin{prop}\label{prop:disk}
No open part of the family~\eqref{eq:cover} lifts, after local marking, into a Teichm\"uller disk. The same holds for the sphere with its~$2h$ ordered branch points.
\end{prop}

\subsection{A norm test on the five-pointed sphere}
We work first with the family over~$T$, since ordering and the further covers used above are locally invertible there. Let~$X_t$ be the double cover in~\eqref{eq:cover}. The map~$b_t:X_t\to\PP^1_x$ of degree~$D_0=2h$ has branch values precisely at the five marks, and every point over them has ramification index at least two. Hence a quadratic differential with at most simple poles at the marks pulls back to a holomorphic one. Indeed a simple pole pulls back to order~$e-2$ at local degree~$e$.

Put
\begin{equation*}
 P_t(x)=(x^3-1)(x-t)(x-\zeta t)\,,\qquad Q_0=\frac{dx^2}{P_t(x)}\,,\qquad Q_1=xQ_0\,.
\end{equation*}
The forms~$Q_0,Q_1$ are independent and form a basis downstairs, since the bundle of quadratic differentials with these five allowed simple poles has degree one. Write~$\Lambda_t$ for the pairing with the tangent~$\partial_t$. Up to a common nonzero normalization this adds the simple-pole coefficients at~$t,\zeta t$ weighted by the velocities~$1,\zeta$. Indeed represent the motion by a smooth vector field equal to the given velocities near the moving points and zero near the others. Pair its~$\bar\partial$ with the differential and apply Stokes' theorem off small neighbourhoods of the poles. We obtain
\begin{equation}\label{eq:pair}
 \Lambda_t(Q_0)=\frac{1}{t(t^3-1)}\,,\qquad
 \Lambda_t(Q_1)=(1+\zeta)t\,\Lambda_t(Q_0)\,.
\end{equation}

For a quadratic differential~$\phi$ upstairs let~$\operatorname{Tr}\phi$ be the sum of its pullbacks along local inverse branches of~$b_t$. In the area norm~$\|\phi\|_1=\int|\phi|$ we have
\begin{equation}\label{eq:trace}
 \|\operatorname{Tr}\phi\|_1\le\|\phi\|_1\,,\qquad
 \Lambda_t^X(\phi)=\Lambda_t(\operatorname{Tr}\phi)\,,
 \qquad \|b_t^*Q\|_1=D_0\|Q\|_1\,,
\end{equation}
where~$\Lambda_t^X$ is the corresponding tangent pairing upstairs. This is the trace description of the cotangent map in~\cite[Remark 4.2]{BS}. The first and third statements follow by change of variables. Integrability gives at most simple poles in the trace by the Laurent coefficient estimates. A pole really can occur. For~$z=w^2$, the trace of~$dw^2$ is~$dz^2/(2z)$. For the middle identity the Beltrami differential representing the motion vanishes near the branch values and pulls back to one representing the lifted family. The topological cover is locally constant in markings, and lifting the motion near each branch value in power coordinates is conformal there. Integrating on the complement gives the identity. In particular the lifted tangent is nonzero by~\eqref{eq:pair}.

\subsection{The extremal differential}
\begin{proof}[Proof of Proposition~\ref{prop:disk}]
Suppose that an open part lies in a disk. The marked map on the universal cover of~$T$ then lies in the same disk by analytic continuation. Indeed the disk is a closed complex submanifold, being isometrically embedded and complete for the Teichm\"uller metric.

On a disk the generating quadratic differential spans a holomorphically varying line and the tangent is represented by a nonzero scalar times~$\overline{\phi}/|\phi|$ for a generator~$\phi$. These are the affine disk formulas, including the nonsquare case via the orientation cover, in~\cite[Section 3.3, (3.10)--(3.12)]{HZ}. For clarity, in a flat chart set~$z_\xi=z+\xi\bar z$ for~$|\xi|<1$. The formula
\begin{equation*}
 z_{\xi+h}=z_\xi+h\frac{\overline{z_\xi}-\bar\xi z_\xi}{1-|\xi|^2}
\end{equation*}
gives the asserted tangent. The transitions are signed translations with translation term~$c+\xi\bar c$, so the relative differentials~$dz_\xi^2$ glue holomorphically. At a singularity of order~$j\ge-1$ centre the flat coordinate at the cone point. In the uniformizing coordinate~$u_\xi=z_\xi^{2/(j+2)}$, using the argument on the cone, we have~$dz_\xi^2=((j+2)/2)^2u_\xi^j\,du_\xi^2$. This extends the line across the singularities with the allowed pole orders.

Normalize the generator by~$\Lambda_t^X(\phi)=D_0\Lambda_t(Q_0)$. It uniquely minimizes the area norm with that pairing. The triangle inequality for the integral against~$\overline{\phi}/|\phi|$ gives minimality, and equality forces the ratio to~$\phi$ to be nonnegative real almost everywhere. Such a meromorphic ratio is constant and normalization fixes it. The normalization is holomorphic, since the tangent pairing is holomorphic and nonzero on the generating line. Continuation may change a marking, but on the same unmarked fibre the constraint and the norm are unchanged. Uniqueness therefore makes the normalized generator single-valued over~$T$.

By~\eqref{eq:trace}, the differential~$b_t^*\operatorname{Tr}\phi/D_0$ has the same pairing and no greater norm. Hence~$\phi=b_t^*q_t$, with
\begin{equation}\label{eq:AB}
 q_t=A(t)Q_0+B(t)Q_1\,,\qquad A(t)+(1+\zeta)t B(t)=1\,.
\end{equation}
The coefficients are holomorphic because the two lifted basis elements are holomorphic and fibrewise independent. Testing the two competitors~$Q_0$ and~$Q_1/((1+\zeta)t)$ by pulling them back and using~$|1+\zeta|=1$ gives
\begin{equation}\label{eq:test}
 \|q_t\|_1\le\min\big\{\|Q_0\|_1,\ \|Q_1\|_1/|t|\big\}\,.
\end{equation}

At any finite missing value~$b$ the only collisions are transverse pairs in disjoint disks. Thus~$\|Q_0\|_1=O(1+\log(1/|t-b|))$. In a disk containing a pair at~$0,u$, rescaling on~$|z|\le2|u|$ bounds the integral of~$1/(|z||z-u|)$ there, and outside use~$2/|z|^2$. On a fixed disk away from the limiting marks, integration of~$|A+Bx|$ controls~$|A|+|B|$ by equivalence of norms. Since~$P_t$ is bounded there, both coefficients grow at most logarithmically. Their singularities are removable by the Laurent coefficient estimates.

At infinity put~$X=1/x$. Then
\begin{equation*}
 Q_1=\frac{dX^2}{(1-X^3)(1-tX)(1-\zeta tX)}\,.
\end{equation*}
Factoring out~$\zeta t^2$ leaves a transverse pair in the parameter~$1/t$, so~$\|Q_1\|_1=O(|t|^{-2}\log|t|)$. On a fixed bounded~$x$-disk away from~$\mu_3$, $|P_t|=O(|t|^2)$. By~\eqref{eq:test},
\begin{equation*}
 |A(t)|+|B(t)|=O\big(|t|^2\|q_t\|_1\big)=O\big(\log|t|/|t|\big)\,.
\end{equation*}
Both entire functions vanish by Liouville's theorem, contrary to~\eqref{eq:AB}.

For the marked sphere replace~$b_t$ by~$\pi$ and~$D_0$ by~$h$. Simple poles at the unramified inverse images of the moving marks are allowed, and all inverse images of the fixed marks are ramified. Thus the same trace and norm proof applies. Permuting the marks under continuation preserves the minimization problem, so the coefficients still descend to~$T$.
\end{proof}

In particular the moduli image cannot be a Teichm\"uller curve. Otherwise the marked image on the universal cover would lie in a countable union of translates of a disk. If no translate contained an open part, its preimage would be discrete, and the union could not cover the parameter domain.

\section{How many Hodge polygons occur?}\label{sec:count}

The normalized Harder--Narasimhan polygon records the successive slopes of~$E$ divided by~$d$, with each slope repeated according to rank. We count polygons in the construction of Section~\ref{sec:maximal}. No assertion of exhaustiveness among all maximal families is needed.

\subsection{Recovery of the ramification indices}
For~$u$ with~$k_u>1$ record the part~$k_u-1$. By~\eqref{eq:indices} these parts form a partition of~$2m-2$ with parts at most~$m-1$. Formula~\eqref{eq:split} gives the normalized slopes, as a multiset,
\begin{equation}\label{eq:list}
 \left\{\frac13\right\}^{2m+1}
 \ \sqcup\ \bigsqcup_{u:\,k_u>1}
 \left\{\frac{1}{3k_u},\frac{2}{3k_u},\ldots,\frac{k_u-1}{3k_u}\right\}.
\end{equation}
Indeed the filtration by decreasing degrees of the summands has semistable successive quotients. The partition can be recovered. If a slope below~$1/3$ occurs, the smallest one determines the largest~$k_u$. Remove one entire block for this~$k_u$ and repeat. This also works with repeated parts.

\subsection{Realization on four branch values}

We prescribe the ramification indices and may choose how to distribute them among the branch fibres. The case of two equal sums uses the long-cycle construction of Edmonds, Kulkarni and Stong~\cite[Lemma 4.2, Corollary 4.4 and the remark on splittability on p.~785]{EKS}. We give the construction explicitly to handle a part that must be cut and then rejoined.

\begin{lemma}\label{lem:parts}
Every partition of~$2m-2$ with parts at most~$m-1$ occurs as the list of positive local degree excesses of a degree~$m$ rational map branched only over any prescribed set of four points. For each~$m\ge3$ four is the smallest bound valid for every such partition.
\end{lemma}

\begin{proof}
The case~$m=1$ is immediate. We compose permutations from right to left. We construct permutations of~$m$ letters with product one, assigning each part~$c$ to a cycle of length~$c+1$. Cycles in one permutation must be disjoint. The main issue is a part which straddles the midpoint of the sum.

For a list of positive integers summing to~$s$, take consecutive cycles on~$s+1$ letters. A part~$c$ uses~$c+1$ consecutive letters, and each cycle starts on the last letter of its predecessor. Group the odd and even positions into two permutations. Within either group the cycles are disjoint. The product of the groups is a single~$(s+1)$-cycle. In fact multiplying the cycles in any order joins distinct orbits at each step. The previously used intervals, with unused letters as singletons, form consecutive blocks, and each letter of the next interval lies in a different block. Multiplication by the next cycle joins the corresponding cycles into one. For the empty list use the identity on one letter.

Arrange the parts in nonincreasing order and cut the sum at~$m-1$. If no part is cut, each half gives two permutations with product an~$m$-cycle. Relabel the second set so its product is the inverse of the first. The resulting four permutations act transitively.

Otherwise write the cut part as~$a_1+a_2$ with both terms positive. The two remaining lists sum to~$m-1-a_1$ and~$m-1-a_2$, respectively. For the first, take the two permutations~$P_1,P_2$ above and adjoin an~$(a_1+1)$-cycle~$A$ meeting their set of letters in exactly one letter. For the second, do the same with~$Q_1,Q_2$ and~$B$ of length~$a_2+1$. Both
\begin{equation*}
 \sigma=P_1P_2 A\,,\qquad \eta=B Q_1 Q_2
\end{equation*}
are~$m$-cycles. The support of~$A$ is a consecutive interval in the cyclic order of~$\sigma$, since the new letters are inserted as one string next to the shared letter. In~$\eta$ the new letters immediately precede the shared letter. If~$B=(b_0\,b_1\,\cdots\,b_{a_2})$ with~$b_0$ the old letter, the consecutive string in~$\eta$ is~$b_1,\ldots,b_{a_2},b_0$.

Relabel the second set to make~$\eta=\sigma^{-1}$. We can still rotate its labels by any power of~$\sigma$. Since~$a_1+a_2+1\le m$, place the two support intervals so they share just one endpoint. Then~$AB$ is a single cycle of the required length~$a_1+a_2+1$. For the moment the five permutations
\begin{equation*}
 P_1,\ P_2,\ AB,\ Q_1,\ Q_2
\end{equation*}
have product one. They act transitively, since~$P_1P_2$ acts transitively on the first old set and the support of~$AB$ meets this set and contains all its missing letters.

We can arrange that~$AB$ and~$P_2$ are disjoint, so that their product is one permutation with exactly the desired cycles. The first list is nonempty, since every part is at most~$m-1$. Its last part~$L$ satisfies~$L\ge a_1+a_2$. Assign the alternating groups so that the last cycle belongs to~$P_1$. Its last~$L$ letters~$x_1,\ldots,x_L$ are fixed by~$P_2$ and occur consecutively in~$P_1P_2$. Attach~$A$ at~$x_L$. Then~$x_1,\ldots,x_L$ remain consecutive in~$\sigma$, followed by the new letters of~$A$. Rotate the labels on the second side so that~$B$ occupies precisely~$x_{L-a_2},\ldots,x_L$. It meets~$A$ only at~$x_L$. Now~$P_2$ fixes every letter of~$AB$. Replacing~$P_2,AB$ by~$P_2AB$ preserves transitivity, since the orbits of a set of permutations are the equivalence classes generated by its individual cycles.

Use the resulting four permutations as monodromies around the prescribed points. The product relation defines a cover of the punctured sphere, connected by transitivity. Lift the complex structure and fill the punctures using power maps of the cycle lengths. The total ramification is~$2m-2$, so the source has genus zero by Riemann--Hurwitz.

For~$m=3$ or~$m\ge5$, take all parts equal to one. Three fibres have room for at most~$3\lfloor m/2\rfloor<2m-2$ points of index two. For~$m=4$ take~$2+1+1+1+1$. Three fibres would require a three-cycle and two double transpositions, impossible since the double transpositions belong to the Klein four group. This last obstruction is also in~\cite[Complement 5.6]{EKS}.
\end{proof}

\subsection{Counting the polygons}
Let~$\mathsf{p}(n)$ denote the partition number, with~$\mathsf{p}(0)=1$. Lemma~\ref{lem:parts} uses only four of the six available points of~$Z_0$. Thus every permitted partition occurs. A partition of~$2m-2$ can have at most one part of size at least~$m$. Removing such a part leaves an arbitrary partition of an integer between~$0$ and~$m-2$. Consequently the exact number of distinct polygons is
\begin{equation}\label{eq:many}
 P_m=\mathsf{p}(2m-2)-\sum_{j=0}^{m-2}\mathsf{p}(j)\sim\mathsf{p}(2m-2)\qquad(m\to\infty)\,.
\end{equation}
Indeed the subtracted term is at most~$(m-1)\mathsf{p}(m-2)$ for~$m\ge2$, and the Hardy--Ramanujan formula~\cite{HR} gives~$\mathsf{p}(n)\sim e^{\pi\sqrt{2n/3}}/(4n\sqrt3)$.

All these polygons occur over a common base for each~$m$. Take one map per partition and a connected component of the fibre product of the ordering covers over~$T$, then compactify. Each projection remains unramified over~$T$. The calculation in Proposition~\ref{prop:jets} applies on the common base and gives the same normalized slopes~\eqref{eq:list}. Proposition~\ref{prop:disk} is local and continues to apply. This proves Theorem~\ref{thm:new}. For instance in genus eleven the partitions~$2+2$, $2+1+1$ and~$1+1+1+1$ give three polygons. After removing the seven common slopes~$1/3$, the remaining slopes come from two copies of~$\{1/9,2/9\}$, one such pair and two copies of~$1/6$, or four copies of~$1/6$, respectively.

\section{Rotation and stabilizers of arcs}\label{sec:rotation}

The examples of Sections~\ref{sec:maximal}--\ref{sec:count} can have different Hodge polygons. Their braid representations nevertheless satisfy the same rotation identities. Here we work with any marked map in Section~\ref{sec:braid}, without the double-cover assumption. Write
\begin{equation*}
 G=\pi_1(U')\,,\qquad q_i=c\circ\rho_i\,,\qquad \delta_i=d'-\deg p^*\psi_i\,.
\end{equation*}
A character below means an additive homomorphism. The defect of a real function~$q$ on~$G$ is the supremum of~$|q(x)+q(y)-q(xy)|$. By~\eqref{eq:properties}, each~$q_i$ is a homogeneous quasimorphism of defect at most one.

\subsection{A test on all words}
Give a compact core~$\Sigma$ of~$U'$ a hyperbolic metric with geodesic boundary. Lift its holonomy to the universal covering group of~$\mathrm{PSL}_2(\R)$, using freeness of~$G$. On this group take the translation number of the lifted circle action, given for a lift~$u$ by~$\lim_{n\to\infty}(u^n(0)-0)/n$ in coordinates of period one. Denote its pullback by~$\operatorname{rot}_\Sigma$, choosing the sign so that the sum on the induced oriented boundary is~$d'$. Here the induced boundary orientation runs clockwise at punctures, so the sum has the opposite sign from the peripheral sum in Section~\ref{sec:braid}. The normalization follows from the area formula~\cite[Lemma 3.7]{Cal}. Its values are integers since each nonidentity holonomy has a fixed point at infinity. A change of lift adds an integral character.

\begin{prop}\label{prop:rot}
One has~$\delta_i=0$ if and only if~$q_i-\operatorname{rot}_\Sigma$ is an integral character. In particular at equality in~\eqref{eq:main} all the~$q_i$ agree with~$\operatorname{rot}_\Sigma$ on the commutator subgroup of~$G$.
\end{prop}
\begin{proof}
Use the induced boundary orientation here, the reverse of the convention in~\eqref{eq:defect}. Lemma~\ref{lem:local} gives~$q_i(\partial\Sigma)=\deg p^*\psi_i$, where evaluation means summing over the components. A character vanishes on this sum, proving sufficiency.

For necessity we use Calegari's extremal uniqueness theorem~\cite[Theorems A and B and Proposition 3.8]{Cal}. For a compact oriented hyperbolic surface with boundary and free fundamental group, a homogeneous quasimorphism of defect at most one evaluating to~$-\chi(\Sigma)$ on the boundary agrees with the rotation quasimorphism modulo a real character. Indeed the boundary has stable commutator length~$-\chi(\Sigma)/2$, so this evaluation makes the quasimorphism extremal. The boundary ray meets the interior of the codimension-one face dual to rotation, and the common evaluation fixes the scale. All the hypotheses hold for~$\Sigma$ when~$\delta_i=0$.

It remains to prove integrality on words outside the commutator subgroup. Peripheral powers give integers by Lemma~\ref{lem:local}. For any other nonidentity word~$\gamma$, apply the cycle construction in Proposition~\ref{prop:word} to the word itself. It lifts to a simple nonperipheral circle, since a peripheral lift would project to a peripheral power. Include this circle in a pants decomposition of the cover. Its two sides have opposite boundary directions (possibly on the same pair of pants), and every pants term for~$i$ vanishes on this cover by~\eqref{eq:psi} and the scaling of degrees.

Put~$\beta=\rho_i(\gamma)$, $k=\lfloor c(\beta)\rfloor$ and~$r=Z^{-k}\beta$, where~$Z$ is the positive full twist. If~$\theta=c(r)>0$, then~$r$ is right-veering, meaning that it sends each based essential arc to itself or to its right. Inserting such a factor cannot decrease the twist coefficient~\cite[Corollaries 5, 14 and 17]{FHT}. Inserting~$r$ on the left of~$r^{-1}x$ gives~$c(r^{-1}x)\le c(x)$ for every braid~$x$. On the side with first boundary~$\gamma^{-1}$, conjugate the based relation so the first braid is~$\beta^{-1}$ and denote the second by~$x$. Central powers cancel and give
\begin{equation*}
 h_i(P)=1+c(\beta^{-1})+c(x)-c(\beta^{-1}x)
 =1-\theta+c(x)-c(r^{-1}x)>0\,,
\end{equation*}
since~$\theta<1$. This contradiction proves the integral assertion. Finally~\eqref{eq:decomp} makes every~$\delta_i$ vanish at equality.
\end{proof}

\subsection{The cost of a subgroup}
There is a quantitative statement which uses only the graph construction. Use the free basis from the bouquet in Proposition~\ref{prop:word}. Represent a finitely generated subgroup~$H\le G$, up to conjugation, by a finite connected labelled graph immersed in that bouquet, with~$v$ vertices and fundamental group mapping onto~$H$. One obtains such a graph by taking the union of based loops for a generating set in the covering graph corresponding to~$H$. The inclusion of a subgraph is injective on fundamental groups.

\begin{prop}\label{prop:sub}
If~$H$ has rank~$r\ge2$ and~$q_i|_H$ is a character, then
\begin{equation}\label{eq:rank}
 \delta_i\ge\left\lceil\frac{r-1}{v}\right\rceil\,.
\end{equation}
\end{prop}
\begin{proof}
Complete the partial permutations as in Proposition~\ref{prop:word} to put the graph in a connected degree~$v$ cover. In the associated surface cover a regular neighbourhood~$W$ of the graph retracts onto it. Thus~$W$ is incompressible and~$-\chi(W)=r-1$. No boundary component bounds a disk in the ambient surface, since each is nontrivial in~$\pi_1(W)$. Decompose~$W$ into~$r-1$ pairs of pants. These pieces extend to a pants decomposition of the cover after adjoining annuli. Indeed a complementary annulus either joins two boundary circles or runs out to a puncture. In the first case use its middle circle as the cut and in the second absorb it into the end. All other complementary components have negative Euler characteristic.

On each piece from~$W$ the three oriented boundaries lie, after basing, in a common conjugate of~$H$. The character assumption gives~$h_i(P)=1$. All other contributions are nonnegative, so~$v\delta_i\ge r-1$ by~\eqref{eq:psi}. Integrality gives~\eqref{eq:rank}.
\end{proof}

Use the pure mapping classes of the marked sphere obtained by transporting the marks. A \emph{simple arc} joins two distinct marks, misses the others and is considered up to isotopy relative to all marks.

\begin{cor}[Arc stabilizers]\label{cor:arc}
If~$\delta_i=0$, the subgroup of~$G$ preserving any particular simple arc from~$i$ is at most cyclic. For a hyperelliptic fibration, suppose for each~$i$ in a set~$I$ that some subgroup of rank~$r_i\ge2$ with~$v_i$ vertices as above preserves an arc from~$i$. Then
\begin{equation}\label{eq:arc}
 2a R_f\ge\sum_{i\in I}\left\lceil\frac{r_i-1}{v_i}\right\rceil\,.
\end{equation}
\end{cor}
\begin{proof}
A pure mapping class preserving such an arc can be represented by a map equal to the identity in a disk neighbourhood of the arc. Isotope it to fix the arc pointwise, then straighten a smaller regular neighbourhood, using that neither endpoint is framed. The complementary disk contains~$N-2$ marks. Fix the neighbourhood once for the chosen arc. With~$i$ at infinity, remove a smaller disk about~$i$ inside this neighbourhood. The complementary disk with~$N-2$ marks lies inside the resulting disk with~$N-1$ marks. Extension by the identity therefore gives a lift in a single conjugate of~$B_{N-2}\subset B_{N-1}$ for every element of the stabilizer. Any two lifts differ by a power of the central full twist by the capping sequence~\cite[Proposition 3.19]{FM}. On the product of this smaller group with the centre, $c$ is the central exponent by~\eqref{eq:properties}. Thus~$q_i$ is a character on the entire stabilizer in~$G$.

A noncyclic subgroup of a free group contains two noncommuting elements, generating a free subgroup of rank two. Proposition~\ref{prop:sub} excludes this when~$\delta_i=0$. For the estimate, apply~\eqref{eq:rank} separately at each mark and sum using~\eqref{eq:decomp}. The covers used to obtain these bounds may differ, since each bounds the original~$\delta_i$. Taking a rank-two subgroup at each mark with a noncyclic stabilizer proves Theorem~\ref{thm:arcs}.
\end{proof}

\subsection{Ramification and near-maximal speed}\label{sub:near}

The defect separates a contribution from the parametrization from one intrinsic to the ordered image. In the setting of Theorem~\ref{thm:decomp}, factor~$p$ through the normalization of its image,
\begin{equation*}
 B'\xrightarrow{\ \nu\ }Y_0\xrightarrow{\ j\ }\Mb_{0,N}\,.
\end{equation*}
Write~$e=\deg\nu$, $A_0=j^{-1}(\M_{0,N})$, $d_0=-\chi(A_0)$ and~$e_q$ for the local degree of~$\nu$ at~$q$. The map~$p$ is nonconstant by non-isotriviality. We have~$\nu^{-1}(A_0)=U'$. Indeed a singular fibre remains singular on stabilization, since contracting each chain of rational bridges replaces it by a node. The equality of coarse moduli maps in Section~\ref{sec:hodge} then rules out a smooth configuration above a singular fibre. Some cross-ratio on~$A_0$ is nonconstant and omits~$0,1,\infty$, so~$Y_0\setminus A_0$ has at least three points.

\begin{prop}\label{prop:normalized}
Set
\begin{equation*}
 b=\sum_{q\in U'}(e_q-1)\,.
\end{equation*}
Then
\begin{equation}\label{eq:normalized}
 2aR_f=N b+e\sum_{i=1}^N\big(d_0-\deg j^*\psi_i\big)\ge N b\,.
\end{equation}
In particular equality in~\eqref{eq:main} forces~$U'\to A_0$ to be a finite unramified cover. If~$2aR_f<N b+e$, every cotangent degree on the normalized image is maximal.
\end{prop}
\begin{proof}
Since~$\nu^{-1}(Y_0\setminus A_0)=D'$, logarithmic Riemann--Hurwitz gives~$d'=e d_0+b$. Each cotangent degree multiplies by~$e$. Substitute into~\eqref{eq:decomp} and apply Proposition~\ref{prop:psi} on~$A_0$. Each term in the remaining sum is a nonnegative integer. If~$b=0$, the finite map~$U'\to A_0$ has no ramification.
\end{proof}

\begin{example}\label{ex:near}
For each~$g=4m-1$ of Theorem~\ref{thm:new} there are families with speed strictly below and tending to~$(g+1)/2$, with noninjective ordered monodromy and~$\mu_{\max}(E)/d\to1/3$.
\end{example}
\begin{proof}
Start with an ordered family from Section~\ref{sec:maximal} with logarithmic degree~$d$. For any~$n\ge1$ take a connected cyclic cover of degree~$n$ ramified only over the punctures. Send two peripheral loops to~$1,-1$ in~$\mathbb Z/n$ and all other generators of a surface presentation to zero. Compactify and take a connected double cover branched at exactly two interior points. Their sum as a divisor has a square root as a line bundle, since multiplication by two on the Jacobian is surjective.

After resolving the base change at the nodes, the Hodge bundle pulls back as in Section~\ref{sec:hodge}. Its splitting gives the largest degree directly. With tildes denoting the new invariants we have
\begin{equation*}
 \widetilde d=2nd+2\,,\qquad \widetilde R=2(g+1)\,,\qquad
 \widetilde L=\frac{g+1}{2}\frac{nd}{nd+1}\,,\qquad
 \frac{\mu_{\max}(\widetilde E)}{\widetilde d}=\frac{nd}{3(nd+1)}\,.
\end{equation*}
The separating count remains zero. The ordered image is unchanged, so its cotangent deficits vanish by~\eqref{eq:normalized} for the starting family. Thus the lower bound in~\eqref{eq:normalized} is attained. The double cover surjects on fundamental groups of the open bases. A loop avoiding the two branch values can be made to lift closed by appending a loop around one of them, null-homotopic on the target. The source and target have free ranks~$2nd+3$ and~$nd+1$, respectively, so there is a nontrivial kernel. The ordered monodromy factors through this map. These families all reparametrize the same nongeodesic image for fixed starting data.
\end{proof}

\section{The estimate for general curve fibrations}\label{sec:other}

On the nonhyperelliptic locus a different calculation suffices. Multiplication of canonical sections detects the special fibres where the rank drops. Keeping its cokernel gives an explicit correction to the estimate obtained from slopes alone.

\subsection{Canonical multiplication}
Write~$E_j=f_*\omega_{S/B}^{\,j}$ and let
\begin{equation*}
 m_2:\operatorname{Sym}^2 E_1\longrightarrow E_2,\qquad
 K=\ker m_2,\qquad \ell=\operatorname{length}\operatorname{coker}m_2\,.
\end{equation*}
On a smooth nonhyperelliptic fibre the products span the bicanonical system by Max Noether's theorem~\cite[Section 2, p.~268]{Noe}, also stated in~\cite[Exercise 3.5]{Laz}. Thus for nonhyperelliptic general fibre the map~$m_2$ is generically surjective and~$\ell$ is finite. Its image is torsion-free on the smooth curve~$B$, so~$K$ is a saturated subbundle of rank
\begin{equation*}
 r=\frac{g(g+1)}2-3(g-1)=\frac{(g-2)(g-3)}2\,.
\end{equation*}

\begin{prop}\label{prop:nonhyp}
Assume the hypotheses of Theorem~\ref{thm:all} and nonhyperelliptic general fibre. Put
\begin{equation*}
 H=rd-\deg K,\qquad C=(2g-2)d-K_{S/B}^2\,,
\end{equation*}
where~$K_{S/B}$ is the relative canonical divisor. Then~$H\ge0$, $C\ge1$ and
\begin{equation}\label{eq:nonhyp}
 g-L_f=\frac{g-2}{g}+\frac{2(\ell+H+C)}{gd}\,.
\end{equation}
Each smooth hyperelliptic fibre contributes at least~$g-2$ to~$\ell$.
\end{prop}
\begin{proof}
For the weight-one variation on~$U$, semistability gives unipotent local monodromy and the extended Hodge bundle is~$E_1$. The Arakelov inequality for subbundles gives
\begin{equation*}
 \mu_{\max}(E_1)\le d/2
\end{equation*}
by the proof of~\cite[Lemma 0.6, weight one, (3)]{MVZ}, or directly by~\cite[Theorem 1.3, (1.1)]{LYZ} with~$n=\nu=1$. If the base is rational, $d>0$ ensures at least three singular fibres. Maximal slopes add under tensor products on a smooth projective curve in characteristic zero~\cite[Theorem 1.7]{BC}. Since~$\operatorname{Sym}^2 E_1$ is a direct summand of~$E_1\otimes E_1$, we get~$\deg K\le rd$, including the case~$K=0$. The strict inequality~$K_{S/B}^2<(2g-2)d$ is due to Tan~\cite[Lemma 3.1, (3)]{Tan} for~$D\ne\varnothing$. In the smooth case it follows from Liu~\cite[p.~689, (2) and Section 2]{KLiu}. Thus~$C$ is a positive integer.

The multiplication sequence and the identity~$\deg\operatorname{Sym}^2 E_1=(g+1)\lambda_f$ give
\begin{equation}\label{eq:mul}
 \deg E_2=(g+1)\lambda_f-rd+H+\ell\,.
\end{equation}
To compute the left side intrinsically, let~$F$ be any fibre. On the normalization of each component, the degree of~$\omega_F$ is twice the genus minus two plus the number of incident node branches. It is nonnegative by relative minimality, since a smooth rational tail would be a vertical exceptional curve. The total degree is~$2g-2>0$. A section of~$\omega_F^{-1}$ vanishes on the components where~$\omega_F$ has positive degree, and the vanishing propagates across the degree-zero components by connectedness. Duality and base change now give~$R^1f_*\omega_{S/B}^2=0$.

Put~$t=(g-1)(g(B)-1)$. Relative duality gives~$R^1f_*\OO_S=E_1^\vee$, whence~$\chi(\OO_S)=\lambda_f+t$. Applying Riemann--Roch on~$B$ and on~$S$ gives
\begin{equation*}
 \deg E_2-3t=\chi(S,\OO_S(2K_{S/B}))=\chi(\OO_S)+K_{S/B}^2-4t\,,
\end{equation*}
since~$K_{S/B}\cdot f^*K_B=4t$. Thus~$\deg E_2=\lambda_f+(2g-2)d-C$. Comparison with~\eqref{eq:mul} yields
\begin{equation*}
 g\lambda_f=(r+2g-2)d-(\ell+H+C)\,.
\end{equation*}
Substituting~$2r=(g-2)(g-3)$ gives~\eqref{eq:nonhyp}.

On a smooth hyperelliptic fibre canonical products span dimension~$2g-1$ by multiplication of binary forms of degree~$g-1$. The bicanonical space has dimension~$3g-3$. Thus the cokernel modulo the local parameter has dimension~$g-2$ by base change on the smooth locus. Its length at the point is at least this dimension.
\end{proof}

\subsection{A bound independent of the base}
\begin{proof}[Proof of Theorem~\ref{thm:all}]
For hyperelliptic general fibre, Theorem~\ref{thm:sharp} gives~$g-L_f\ge(g-1)/2\ge1/2$. Otherwise~$g\ge3$. In Proposition~\ref{prop:nonhyp}, using~$C\ge1$ gives
\begin{equation*}
 g-L_f\ge\frac{g-2}{g}+\frac{2(\ell+1)}{gd}>\frac13\,.\qedhere
\end{equation*}
\end{proof}

For a genus-three fibration with nonhyperelliptic general fibre the kernel has rank zero. If~$n$ smooth fibres are hyperelliptic, then~$\ell\ge n$ and~$L_f\le 8/3-2(n+1)/(3d)$. This bound retains information about individual smooth fibres even when the base and its set of punctures are fixed.

\section{Testing semistability by local monodromy}\label{sec:local}

The sharp upper bound in Theorem~\ref{thm:sharp} is incompatible with the existence statement of Bieri~\cite[Theorem 1.4]{Bie}. The two speed conventions agree. In the notation of~\cite[Section 3]{Bie}, our~$\lambda_f$ is~$\chi_f$, whereas the symbol~$\lambda_f$ there denotes~$K_{S/B}^2/\chi_f$. The global inequality rules out the asserted speeds for semistable hyperelliptic fibrations. The independent local test below concerns the particular families proposed in the proof. Resolving the surface of a double cover need not give reduced nodal fibres over the original base.

\subsection{A local eigenvalue}
In this section~$m$ denotes the size of a cluster of branch points. It is independent of the covering degree used in Section~\ref{sec:maximal}.

\begin{lemma}\label{lem:mon}
Let a smooth proper family of curves on a punctured disk contain, near a cluster of branch points, the double cover
\begin{equation}\label{eq:cluster}
 w^2=t^\delta (y^m-t^e)\,u(y,t),
 \qquad m\ge3,\quad e\ge1,\quad \delta\in\{0,1\},
\end{equation}
where $t$ is the base coordinate, $m,e$ are integers and $u$ is a holomorphic unit on a bidisk about the origin. If
\begin{equation}\label{eq:eigen}
 \xi=(-1)^{e+\delta}\exp(2\pi i e/m)\ne1 ,
\end{equation}
there is no semistable model over this disk without changing the base.
\end{lemma}
\begin{proof}
Absorb a square root of the unit into $w$. Write $t=s^{2m}$ and set
\[
 y=s^{2e}Y,\qquad w=s^{m(e+\delta)}W .
\]
For fixed $R>1$ the compact surface with boundary
$C_R=\{W^2=Y^m-1,\ |Y|\le R\}$ embeds by this formula in each sufficiently small nonzero fibre. The embeddings along one positive turn of $t$ return with the automorphism
\[
 A:(Y,W)\longmapsto
       \big(\exp(2\pi i e/m)Y,\,(-1)^{e+\delta}W\big).
\]
Thus the map on $H_1(-,\C)$ induced by the inclusion of $C_R$ into the fibre intertwines $A_*$ with transport. Indeed any cycle carried by the displayed embeddings moves continuously along the lifted path.

The kernel of the homology map lies in the radical of the intersection pairing of $C_R$, since intersections of interior cycles can be calculated inside the larger surface. This radical is generated by boundary circles. Killing it gives $H_1(\bar C,\C)$, where $\bar C$ is the smooth projective completion of $W^2=Y^m-1$. Indeed the part over the exterior disk consists of one or two capping disks according to the parity of $m$. Hence the compact curve homology is a monodromy subquotient of the original fibre homology. The form $dY/W$ is nonzero and holomorphic on $\bar C$ for $m\ge3$, and $A^*$ multiplies it by $\xi$. Thus the subquotient has nonunipotent monodromy when \eqref{eq:eigen} holds.

In a semistable model the local plumbings give a product of twists about disjoint vanishing circles. On homology each twist adds the signed intersection with its circle times that circle. The resulting monodromy $T$ has $(T-I)^2=0$ because all these intersections between circles vanish. This contradicts the subquotient just obtained.
\end{proof}

\subsection{The proposed examples}
The proof of~\cite[Theorem 1.4, pp.~1876 and 1897]{Bie} uses Examples 5.21, 5.17, 5.16, 5.20 and 5.22 for parts (i)--(v), respectively. We also treat the related Examples 5.18 and 5.19. We keep the original base throughout the test.

There is a distinction between the criterion needed in Example 5.16 and the statement of~\cite[Proposition 5.11, p.~1896]{Bie}. The proposition assumes semistability and deduces conditions on the branch divisor. The inference of semistability at the end of Example 5.16 on p.~1899 would require the converse. We can check the punctured families without making such an inference.

In~\cite[Section 5.4, pp.~1897--1901]{Bie} the branch curve is given by $a(y)=b(t)$, where, locally in the notation of that paper, $a$ is the degree-$m$ map followed by the double map and $m=g+1$. We read the composition according to the specified ramification, so $a$ has two points of local degree $m$ over zero. If the base map has local degree $e$, local changes of coordinates give $y^m=t^e$. Adding the vertical fibre to the branch divisor contributes $\delta=1$ in \eqref{eq:cluster}. These data are unchanged on the punctured disk by the subsequent resolution. Table~\ref{tab:examples} uses the variable of $b$ as base, as required by the local equations and genera in that section, including in Examples 5.18 and 5.19 where the projection is printed as $\mathrm{pr}_1$. The literal first projection would give four and six branch points on the general fibre, hence genera one and two, respectively.

\begin{table}[!ht]
\centering
\caption{Local data above zero in Bieri's constructions. In each row $m=g+1$.}\label{tab:examples}
\renewcommand{\arraystretch}{1.15}
\small
\begin{tabular}{@{}clccc@{}}
\toprule
Example in~\cite{Bie}& Genus & $e$ & $\delta$ & Eigenvalue~$\xi$\\
\midrule
5.16 & odd $g\ge5$ & 4 & 0 & $\exp(8\pi i/m)$\\
5.17 & $g=3$ & 3 & 1 & $\exp(6\pi i/m)$\\
5.18 & $g\equiv1\bmod4$, $g\ge5$ & 4 & 0 & $\exp(8\pi i/m)$\\
5.19 & $g\equiv1\bmod6$, $g\ge7$ & 6 & 0 & $\exp(12\pi i/m)$\\
5.20 & even $g\ge4$ & $m$ & 0 & $-1$\\
5.21 & $g=2$ & 5 & 1 & $\exp(10\pi i/m)$\\
5.22 & $4\mid g$, $g\ge4$ & 4 & 0 & $\exp(8\pi i/m)$\\
\bottomrule
\end{tabular}
\end{table}

In every row except 5.20 the integer~$e+\delta$ is even and~$m$ does not divide~$e$. In 5.20 the integer~$e+\delta$ is odd and~$e=m$. Lemma~\ref{lem:mon} thus excludes semistability over the stated base in every row. Two calculations illustrate the roles of the two factors of~$\xi$.

In Example 5.20 the branch permutation is trivial, but the covering involution survives. After absorbing a unit the equation is~$w^2=y^m-t^m$ with~$m$ odd. On the blowup chart~$y=tY$, put~$W=w/t^{(m-1)/2}$. The normalized equation becomes
\begin{equation*}
 W^2=t(Y^m-1)\,.
\end{equation*}
Where~$Y^m\ne1$, the surface is smooth and~$t$ vanishes to order two along~$W=0$. This exhibits a nonreduced component on that model. The eigenvalue~$-1$ rules out every semistable model over the same disk.

In Example 5.21 the vertical branch component gives~$w^2=t(y^3-t^5)$. The substitutions~$t=s^6$, $y=s^{10}Y$, $w=s^{18}W$ give~$W^2=Y^3-1$. A positive turn of~$t$ multiplies~$Y$ by~$\exp(4\pi i/3)$ and fixes~$W$. This excludes the proposed semistable example of speed~$8/5$ in genus two, where Theorem~\ref{thm:sharp} gives the maximum~$3/2$.

The test gives no conclusion when~$\xi=1$, as in the genus-three specialization of Example 5.16. A ramified base change may also remove the obstruction. In the local equation of Example 5.20, the change~$t=s^2$ gives the exponent~$2m$ of Example~\ref{ex:two}. The comparison is local. The Hodge degree after stable reduction must be computed on the resulting semistable model.

\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\begingroup
\small\raggedright
\phantomsection

\endgroup

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}